\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.9cm]{geometry}
\usepackage{microtype}
\usepackage{array}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A simple cyclic 2-(55,10,7) design},pdfauthor={Vassilis Papadimas}}
\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\PSL}{PSL}

\title{A simple cyclic $2$-$(55,10,7)$ design}
\author{Vassilis Papadimas}
\email{vassilis@papadim.as}
\date{2 January 2027}

\begin{document}

\begin{abstract}
We construct a simple $2$-$(55,10,7)$ design. This settles one of the three values $\lambda=3,6,7$ for which Kr\v{c}adinac left open the existence of simple $2$-$(55,10,\lambda)$ designs. The $231$ blocks are the translates modulo $55$ of five base blocks, and the full automorphism group is cyclic of order $55$. We also show that a cyclic $2$-$(55,10,\lambda)$ design, with repeated blocks allowed, exists if and only if $\lambda\in\{5,7\}$ or $\lambda\ge 9$. In particular, no cyclic design exists for the two remaining values $\lambda=3$ and $\lambda=6$.
\end{abstract}

\maketitle

\section{Introduction}

A $2$-$(v,k,\lambda)$ design is a set of $v$ points together with a collection of $k$-element subsets, called blocks, such that any two different points lie together in exactly $\lambda$ blocks. It is \emph{simple} if no block is repeated. Deciding which parameters belong to a design is a basic problem of design theory, and it is open for many small parameters that satisfy the obvious counting conditions.

Here we take $v=55$ and $k=10$. Every point then lies in $6\lambda$ blocks and there are $33\lambda$ blocks, so divisibility excludes no value of $\lambda$. There is no design with $\lambda=1$ or $\lambda=2$; see \cite[Section~3]{Kr}. For simple designs it suffices to consider $\lambda\le M=\frac12\binom{53}{8}=443161355$, because the $10$-sets that are not blocks of a simple design form a simple design with $\binom{53}{8}-\lambda$ in place of $\lambda$. Designs with $\lambda=4$ were found by Crnkovi\'c and \v{S}vob \cite{CS} and by Kr\v{c}adinac \cite{Kr}. Kr\v{c}adinac \cite[Theorem~3.2]{Kr} showed that simple designs exist for $\lambda=4$, for $\lambda=5$ and for $8\le\lambda\le M$. He reported that $\lambda=3,6,7$ were the only open cases, and that various prescribed automorphism groups had given no examples for them. His online table \cite{KrW} still listed all three as unknown on 2 January 2027. We settle the case $\lambda=7$, which lies just outside the standard table of small designs \cite[Table~1.35]{MR} because that table stops at $41$ blocks through each point.

Let $\Z_{55}$ be the integers modulo $55$. The \emph{translates} of a set $B\subset\Z_{55}$ are the sets $B+t=\{x+t:x\in B\}$ with $t\in\Z_{55}$.

\begin{theorem}\label{thm:design}
Let
\begin{align*}
S   &= \{0,1,11,12,22,23,33,34,44,45\},\\
B_1 &= \{0,6,15,16,18,23,41,42,50,54\},\\
B_2 &= \{0,12,21,25,27,30,34,37,38,53\},\\
B_3 &= \{0,2,6,20,27,35,37,49,51,54\},\\
B_4 &= \{0,1,6,15,30,34,37,45,47,50\}.
\end{align*}
The different translates of these five sets are the blocks of a simple $2$-$(55,10,7)$ design with point set $\Z_{55}$. The full automorphism group of this design is cyclic of order $55$.
\end{theorem}

Hence the existence of simple $2$-$(55,10,\lambda)$ designs with $\lambda\le M$ is now open only for $\lambda=3$ and $\lambda=6$. The design was found by a computer search, but the proof in Section~\ref{sec:design} that it is a simple design can be checked by hand. Only the statement on its automorphism group relies on a computer.

A design is \emph{cyclic} if it has an automorphism that permutes the points in a single cycle. The design of Theorem~\ref{thm:design} is cyclic, because $x\mapsto x+1$ is such an automorphism. Our second result shows that cyclic designs cannot settle the two remaining cases.

\begin{theorem}\label{thm:cyclic}
A cyclic $2$-$(55,10,\lambda)$ design, possibly with repeated blocks, exists if and only if $\lambda\in\{5,7\}$ or $\lambda\ge 9$.
\end{theorem}

Cyclic designs with $\lambda=5$ were already known \cite[Section~3]{Kr}. The nonexistence part of Theorem~\ref{thm:cyclic} is a short counting argument modulo $11$.

\section{Proof of Theorem~\ref{thm:design}}\label{sec:design}

We first note how many translates a $10$-set $B\subset\Z_{55}$ has. If $B+t=B$ for some $t\ne0$, then $B$ is a union of cosets of the subgroup generated by $t$. The order of this subgroup divides both $10$ and $55$, so it is $5$. Hence $B$ is a union of two cosets of
\[
H=\{0,11,22,33,44\},
\]
and it has exactly $11$ translates. Every other $10$-set has $55$ different translates.

For $d\in\Z_{55}$ with $d\ne0$ let $\Delta_B(d)$ be the number of $x\in B$ with $x+d\in B$. Two points $y$ and $y+d$ both lie in $B+t$ exactly when $x=y-t$ satisfies $x\in B$ and $x+d\in B$. So this happens for exactly $\Delta_B(d)$ values of $t$.

The set $S$ consists of the elements congruent to $0$ or $1$ modulo $11$. It is a union of two cosets of $H$, so each of its $11$ translates occurs for five values of $t$, and $\Delta_S(d)/5$ of them contain $y$ and $y+d$. For $B=B_i$ we have $\Delta_B(11)\le3$, whereas a union of two cosets of $H$ has $\Delta(11)=10$. So each $B_i$ has $55$ different translates, and $\Delta_{B_i}(d)$ of them contain $y$ and $y+d$. Table~\ref{tab:diff} lists these numbers for $1\le d\le27$. This is enough because $\Delta_B(-d)=\Delta_B(d)$. Every column has sum $7$, so any two different points lie together in exactly $7$ blocks.

\begin{table}[ht]
\caption{The number of blocks that contain two given points with difference $d$, for the translates of each base block.}\label{tab:diff}
\footnotesize\setlength{\tabcolsep}{2.1pt}
\begin{tabular}{@{}l@{\hspace{5pt}}*{27}{w{r}{0.95em}}@{}}
\toprule
$d$   & 1&2&3&4&5&6&7&8&9&10&11&12&13&14&15&16&17&18&19&20&21&22&23&24&25&26&27\\
\midrule
$B_1$ & 3&1&1&1&2&1&2&2&2&1&1&2&2&1&1&2&2&2&3&2&1&0&3&2&1&2&2\\
$B_2$ & 1&2&2&3&1&1&2&1&3&1&1&2&3&1&2&2&2&2&1&0&2&1&2&0&3&2&2\\
$B_3$ & 1&3&2&2&1&3&2&2&0&2&0&2&0&3&1&1&2&2&1&3&2&2&0&3&1&2&2\\
$B_4$ & 1&1&2&1&3&2&1&2&2&2&3&0&2&2&3&2&1&1&2&2&1&2&1&2&2&1&1\\
$S$   & 1&0&0&0&0&0&0&0&0&1&2&1&0&0&0&0&0&0&0&0&1&2&1&0&0&0&0\\
\midrule
sum   & 7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7&7\\
\bottomrule
\end{tabular}
\end{table}

The number of blocks is $11+4\cdot55=231$. No block is a translate of two of the five base blocks, because translates of the same set have the same function $\Delta$, the rows for $B_1,\dots,B_4$ in Table~\ref{tab:diff} are different, and $S$ has a different number of translates. So the design is simple.

Since the design is simple, we regard an automorphism as a permutation of the points that maps blocks to blocks; one that fixes every point also fixes every block. The translations $x\mapsto x+t$ form a cyclic group of $55$ automorphisms that is transitive on the points. It remains to show that only the identity fixes the point $0$. We checked this by computer with the following colouring procedure. At the start, the point $0$ has one colour, the other points have a second colour, and all blocks have the same colour. In each round, blocks $B$ and $C$ keep a common colour only if they had the same old colour, the same multiset of colours of points, and the same multiset of pairs $(|B\cap X|,\text{colour of }X)$ where $X$ runs over all blocks. Then two points keep a common colour only if they had the same old colour and the blocks through them have the same multiset of new colours. An automorphism that fixes $0$ preserves the colours in every round. After two rounds all $55$ points have different colours, so such an automorphism is the identity.\qed

\section{Proof of Theorem~\ref{thm:cyclic}}\label{sec:cyclic}

\begin{table}[t]
\caption{Simple cyclic $2$-$(55,10,\lambda)$ designs. The blocks are all translates of the listed sets and, for each $\delta$ in the second column, the $11$ translates of $\{x\in\Z_{55}: x\equiv0\text{ or }\delta\pmod{11}\}$.}\label{tab:base}
\footnotesize
\begin{tabular}{@{}rlll@{}}
\toprule
$\lambda$ & $\delta$ & \multicolumn{2}{l}{base blocks with $55$ translates}\\
\midrule
5  & --         & 0, 15, 22, 25, 27, 32, 42, 43, 48, 51 & 0, 1, 6, 13, 15, 19, 33, 44, 52, 53\\
   &            & 0, 2, 6, 22, 23, 34, 37, 47, 48, 53   & \\[3pt]
9  & 1, 2       & 0, 7, 20, 25, 27, 39, 42, 45, 46, 53  & 0, 5, 6, 7, 11, 15, 18, 31, 41, 45\\
   &            & 0, 8, 10, 24, 25, 27, 29, 48, 50, 51  & 0, 1, 7, 13, 19, 29, 32, 39, 47, 50\\
   &            & 0, 1, 4, 9, 23, 39, 41, 47, 50, 51    & \\[3pt]
11 & 1, 2, 3    & 0, 3, 6, 10, 11, 21, 34, 39, 42, 49   & 0, 17, 18, 20, 24, 30, 38, 39, 43, 47\\
   &            & 0, 1, 6, 20, 29, 30, 32, 36, 47, 49   & 0, 1, 6, 16, 30, 34, 38, 40, 47, 52\\
   &            & 0, 6, 13, 16, 20, 21, 32, 41, 48, 50  & 0, 1, 24, 36, 39, 41, 49, 51, 53, 54\\[3pt]
13 & 1, 2, 3, 4 & 0, 2, 3, 6, 33, 34, 42, 49, 50, 54    & 0, 2, 6, 15, 16, 25, 29, 30, 42, 45\\
   &            & 0, 7, 9, 11, 16, 27, 33, 37, 39, 52   & 0, 1, 13, 14, 19, 20, 21, 29, 37, 50\\
   &            & 0, 1, 16, 21, 38, 40, 42, 48, 50, 52  & 0, 5, 7, 10, 13, 30, 31, 38, 48, 51\\
   &            & 0, 5, 20, 23, 26, 32, 41, 43, 46, 50  & \\
\bottomrule
\end{tabular}
\end{table}

Suppose first that a cyclic $2$-$(55,10,\lambda)$ design is given. We may assume that its points are the elements of $\Z_{55}$ and that $x\mapsto x+1$ is an automorphism. The blocks then split into orbits under translation. By Section~\ref{sec:design}, an orbit has length $55$, or it has length $11$ and its blocks are unions of two cosets of $H$. Let $a$ be the number of orbits of length $55$, let $A_1,\dots,A_a$ be base blocks for them, and let $s$ be the number of orbits of length $11$. Here a repeated orbit is counted as often as it occurs. There are $33\lambda$ blocks, so
\begin{equation}\label{eq:count}
5a+s=3\lambda .
\end{equation}
Two different points that are congruent modulo $11$ lie in the same coset of $H$, and each orbit of length $11$ has exactly two blocks that contain this coset. Hence $2s\le\lambda$.

If $\lambda=1$ then $s=0$, and if $\lambda=3$ then $s\le1$. In both cases \eqref{eq:count} has no solution. Now let $\lambda=2m$ with $1\le m\le4$. Then $s\le m$, and \eqref{eq:count} gives $s\equiv6m\equiv m\pmod5$. So $s=m$ and $a=m$. In particular $2s=\lambda$, so two different points that are congruent modulo $11$ lie together only in blocks from the orbits of length $11$. Therefore the ten points of each $A_i$ are pairwise incongruent modulo $11$, and they represent all residue classes modulo $11$ except one.

Fix an integer $c$ that is not divisible by $11$. For each $i$ there are exactly nine pairs $(x,y)$ of points of $A_i$ with $y-x\equiv c\pmod{11}$, because two of the eleven pairs of residue classes $(r,r+c)$ involve the missing class. So $A_1,\dots,A_m$ contain $9m$ such pairs in total. We count these pairs again by their differences. There are five elements $d\in\Z_{55}$ with $d\equiv c\pmod{11}$. For each of them, the points $0$ and $d$ lie together in $\lambda$ blocks. Let $\mu$ be the number of these blocks that come from orbits of length $11$. Since such blocks are unions of cosets of $H$, the number $\mu$ is the same for all five values of $d$. The other $\lambda-\mu$ blocks come from orbits of length $55$, so $\Delta_{A_1}(d)+\dots+\Delta_{A_m}(d)=\lambda-\mu$. Summing over the five values of $d$ gives
\[
9m=5(\lambda-\mu),
\]
which is impossible for $1\le m\le4$. So there is no cyclic design with $\lambda\in\{1,2,3,4,6,8\}$.

Conversely, Theorem~\ref{thm:design} and Table~\ref{tab:base} give cyclic designs for $\lambda=5,7,9,11,13$. We checked by computer that the sets in Table~\ref{tab:base} give simple designs. The blocks of two cyclic designs on $\Z_{55}$, with parameters $\lambda$ and $\lambda'$, together form a cyclic design with parameter $\lambda+\lambda'$. This gives $\lambda=10=5+5$ and $\lambda=12=5+7$. So all values $9,10,11,12,13$ occur, and adding copies of the design with $\lambda=5$ gives every $\lambda\ge9$.\qed

Repeated blocks are not needed for $\lambda=10$ and $\lambda=12$ either. Let $\mathcal{D}_5$ be the design with $\lambda=5$ in Table~\ref{tab:base}. We checked by computer that $\mathcal{D}_5$ has no block in common with its image under $x\mapsto2x$, which is again a cyclic design, and none in common with the design of Theorem~\ref{thm:design}. So there are simple cyclic designs for $\lambda=5,7,9,10,11,12,13$.

\section{The two remaining cases}\label{sec:remaining}

For $\lambda=3$ and $\lambda=6$ we know of no design at all, simple or not; both cases are listed as unknown in \cite[Table~1.35]{MR}. By Theorem~\ref{thm:cyclic} such a design cannot be cyclic. In fact it has no automorphism $\alpha$ of order $55$. To see this, let $F$ be the set of points fixed by $\beta=\alpha^5$, which has order $11$, and suppose that $F$ is not empty. Then $|F|\in\{11,22,33,44\}$. At most $\lambda<11$ different blocks contain two given points of $F$, so $\beta$ fixes each of these blocks. A block fixed by $\beta$ is a union of orbits of $\beta$ and has only $10$ points, so it is contained in $F$. Hence the blocks contained in $F$ form a $2$-$(|F|,10,\lambda)$ design, in which every point lies in $\lambda(|F|-1)/9$ blocks. For $\lambda=3$ and $\lambda=6$ this is an integer only if $|F|=22$, and then the number of blocks would be $77/5$ or $154/5$. So $F$ is empty, every cycle of $\alpha$ has length $11$ or $55$, and $\alpha$ is a single cycle of length $55$, contrary to Theorem~\ref{thm:cyclic}. The nonabelian group of order $55$ also acts regularly on $55$ points. Our results do not exclude it, and we have not examined it.

We also applied the method of Kramer and Mesner \cite{KM} to the group $\PSL(2,11)$, which Kr\v{c}adinac used for $\lambda=4$. Up to equivalence, this group has two transitive actions on $55$ points, with point stabilisers of order $12$ that are dihedral in one case and alternating in the other. An exhaustive computation shows that neither action leaves a $2$-$(55,10,\lambda)$ design with $\lambda=3$ or $\lambda=6$ invariant, even if repeated blocks are allowed. Kr\v{c}adinac does not say which groups he tried for these values, so this may repeat part of his work.

We have not tried to classify the cyclic designs with $\lambda=7$.

\section*{Ancillary files}

The directory \texttt{anc} contains the list \texttt{blocks.csv} of the $231$ blocks and the program \texttt{verify.py}. The program checks Table~\ref{tab:diff}, the design of Theorem~\ref{thm:design} and its automorphism group, the designs of Table~\ref{tab:base}, the simple designs with $\lambda=10$ and $\lambda=12$, and the computation in Section~\ref{sec:remaining}. It needs only Python 3.8 or later and runs in a few seconds.

\end{document}